\pdfoutput=1
\documentclass[preprint,11pt]{elsarticle}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{geometry,booktabs,float,algpseudocode}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,62,102}
\hypersetup{colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
  pdftitle={Approximate EFX for Indivisible Chores via Integral Transfers},
  pdfauthor={Tianhang Lu, Han Xiao, Qizhi Fang},
  pdfsubject={Fair division and approximation algorithms}}
\AtBeginDocument{\hypersetup{citecolor=ink,linkcolor=ink,urlcolor=ink}}
\biboptions{sort&compress}
\makeatletter
\def\ps@pprintTitle{\let\@oddhead\@empty\let\@evenhead\@empty
  \def\@oddfoot{\footnotesize \hfill\thepage}
  \let\@evenfoot\@oddfoot}
\makeatother
\floatstyle{ruled}
\newfloat{algorithm}{tbp}{loa}
\floatname{algorithm}{Algorithm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{property}[theorem]{Property}
\newtheorem{example}[theorem]{Example}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\LL}{\mathrm{L}}
\newcommand{\Balance}{\mathrm{Balance}}
\newcommand{\Pick}{\mathrm{Pick}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ee}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}

\allowdisplaybreaks[1]
\begin{document}
\begin{frontmatter}
\title{Approximate EFX for Indivisible Chores via Integral Transfers}
\author{Tianhang Lu}
\author{Han Xiao}
\author{Qizhi Fang}
\address{School of Mathematical Sciences, Ocean University of China, Qingdao, China\\[2pt]
  \normalfont\ttfamily
  \href{mailto:lutianhang@stu.ouc.edu.cn}{lutianhang@stu.ouc.edu.cn},
  \href{mailto:hxiao@ouc.edu.cn}{hxiao@ouc.edu.cn},
  \href{mailto:qfang@ouc.edu.cn}{qfang@ouc.edu.cn}}
\begin{abstract}
We give a deterministic polynomial-time algorithm for dividing indivisible chores among $n$ agents with nonnegative rational additive costs.
It achieves envy-freeness up to any chore (EFX) within a factor of $3-\Theta(n^{-1/2})$.
Following Qin et al., we measure a bundle's load by summing prices capped at one per chore.
A lower target load improves the approximation but can leave some bundles too cheap to serve as benchmarks for others.
When a search for transfers of whole chores fails to raise a low load, we retain the bundles of the agents it reaches and rebalance the rest.
This limits the loss in the potential used to prove termination.
One round of choices among chores and bundles completes the allocation.
\end{abstract}
\end{frontmatter}

\section{Introduction}\label{sec:intro}

How should a hospital assign night shifts when a shift that suits one nurse may be costly for another?
An assignment is \emph{envy-free} if no nurse prefers a colleague's schedule to her own.
Yet if two nurses must cover a single shift that both find costly, whoever takes it envies the other.
For such \emph{indivisible chores} \cite{overview}, \emph{envy-freeness up to one item} (EF1) \cite{lg,bud} requires that an envious agent can eliminate her envy of another by removing some chore from her own bundle.
For $n$ agents with nonnegative additive costs, we can compute an EF1 allocation in polynomial time \cite{bhaskar}.

The choice of which shift to remove matters.
Suppose a nurse assigns costs of eight and one to her shifts and a cost of two to a colleague's schedule.
Removing the costlier shift eliminates her envy, but removing the cheaper one leaves her with a cost of eight against two.
\emph{Envy-freeness up to any chore} (EFX) requires envy to disappear whichever chore is removed.
For additive costs, removing a least costly chore leaves the largest residual cost and is therefore the hardest test.

Since EFX can fail even for positive additive costs \cite{he}, we consider multiplicative approximations.
For $\alpha\ge1$, an allocation is $\alpha$-EFX if, after removing any one of her chores, each agent incurs at most $\alpha$ times the cost she assigns to any other bundle.
A $2$-EFX allocation always exists for positive additive costs \cite{two}.
Two polynomial-time algorithms achieve $3+\ee$ for arbitrarily small $\ee>0$ \cite{flow,mirror}.
Can a polynomial-time algorithm guarantee a factor strictly below three for every $n$?

\subsection{Related Work}

For goods, the EFX comparison removes an item from the \emph{envied} bundle \cite{mn,lex}.
With additive valuations, EFX allocations exist for three agents \cite{cthree} and for arbitrary $n$ when all values lie in a common two-element set \cite{twogood}.
Adding a good can only help its recipient in these comparisons.
Even a cheap chore can destroy EFX, since removing it tests the full cost of the recipient's previous bundle.

For chores, exact EFX is tractable under several restrictions on preferences.
Kobayashi, Mahara and Sakamoto \cite{matching} use matching when all but one agent rank the chores in the same order.
Aziz et al.\ \cite{aziztypes} allow different rankings if the chores admit a common partition into two types and each agent assigns equal costs within each type.

Restricting only the cost values lets agents classify the chores differently.
For costs in $\{0,1\}$, Tao et al.\ \cite{tao} compute an EFX and Pareto-optimal allocation.
For two positive costs, Garg, Murhekar and Qin \cite{gm} obtain EFX and fractional Pareto optimality for three agents.
Even if chores could be split, no reassignment could then lower one agent's cost without raising another's.
He and Tao \cite{he} establish EFX for four agents in this setting, although EFX can then conflict with Pareto optimality.
For arbitrary $n$ and costs in $\{1,k\}$ with $k>1$, Lin, Wu and Zhou \cite{lin} convert an EF1 allocation supported by prices \cite{ebadian,gm22} into a $(2-1/k)$-EFX allocation while preserving fractional Pareto optimality.

Early counterexamples to EFX for superadditive \cite{csnegative} and submodular costs \cite{note} relied on interactions between chores.
He and Tao \cite{he} construct an additive instance without EFX for each $n\ge4$ using only three positive costs and three chore types.
In a four-agent, ten-chore instance of Qin et al.\ \cite{flow}, every allocation requires a factor of at least $11/10$.
How closely can a polynomial-time algorithm approach EFX?
For three agents, Afshinmehr et al.\ \cite{twoapprox} achieve $2$-EFX even for subadditive costs.
For $n\ge4$, the algorithm of Zhou and Wu \cite{zhou} gives a factor of $3n^2-n$ for additive costs.

To obtain a guarantee independent of $n$, one can start from an \emph{earning-restricted equilibrium}.
In this fractional market, each chore has a limit on the total payment agents can earn by performing it.
Garg, Murhekar and Qin \cite{constant} obtain $4$-EFX by rounding such an equilibrium and exchanging chores.
Garg and Murhekar \cite{two} improve the bound to $2$ by letting an envious agent exchange a costly chore for another agent's entire bundle.
The swaps take polynomial time once one has an allocation that is EF1 at prices supporting the assignment.
Finding this initial allocation is the computational obstacle.
Mahara's fixed-point proof \cite{mahara} establishes the existence of such prices but gives no polynomial-time algorithm to find them.

Two algorithms achieve a factor of $3+\ee$ in time polynomial in the input length and $1/\ee$.
Murhekar \cite{mirror} approximates an earning-restricted equilibrium by mirror ascent and uses a price threshold to choose which chores to swap and who receives them.
Qin et al.\ \cite{flow} balance a fractional assignment by maximum flow, adjust prices using minimum cuts, and round by matching before reallocating packets of chores in two passes.
Table~\ref{tab:results} highlights the gap between the existence bound and the polynomial-time guarantees.
Both algorithms approach three from above as $\ee$ decreases.
We obtain a factor below three for every $n$, including when some costs are zero.

\begin{table}[!htb]
\centering
\caption{EFX factors for complete allocations of additive chores, with $K=\max\{7,\lceil\sqrt n\rceil\}$.}\label{tab:results}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Guarantee & Costs & EFX factor & Reference \\
\midrule
Existence & Positive & $2$ & Garg and Murhekar \cite{two}\\
Polynomial time & Positive & $3+\ee$ & Murhekar \cite{mirror}\\
Polynomial time & Nonnegative & $3+\ee$ & Qin et al.\ \cite{flow}\\
Polynomial time & Nonnegative & $3-1/(3K)$ & This work (Theorem~\ref{thm:main})\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Our Results and Techniques}

\begin{theorem}\label{thm:main}
For $n\ge 1$ agents and $m\ge 0$ indivisible chores with nonnegative rational additive costs, a deterministic algorithm computes an $\alpha_n$-EFX allocation in time polynomial in the binary input length, where
$$
 K=\max\{7,\lceil\sqrt n\rceil\},\qquad
 \alpha_n=3-\frac{1}{3K}.
$$
\end{theorem}

Qin et al.\ \cite[Appendix~C]{flow} give instances on which the factor of their rounding and reallocation procedure approaches three.
We use their capped prices to guide transfers of whole chores.
After scaling each agent's costs, we price each chore at its lowest scaled cost.
We define the \emph{load} of a bundle as the sum of its prices, each capped at one.
This gives a common lower bound on the scaled cost of the bundle to every agent.
Since transferring a chore increases the recipient's load by at most one, a recipient of load at most two may end up with load three.
Lowering the target to $2-\eta$ reduces this upper bound to $3-\eta$.

The difficulty is to keep every bundle's load at least one so that it can serve as a benchmark for the other agents.
When a search fails to raise a low load, the agents it reaches already hold every chore they are eligible to receive.
We retain their bundles and rebalance the remaining chores at adjusted prices.
In the potential analysis, we spread the adjustment over the uncapped chores in the retained bundles, which limits the loss to a term quadratic in $\eta$.

A chore priced at or above the cap contributes only one unit of load but can be arbitrarily costly to its owner.
For each such chore we let her choose a single chore or a completed bundle.
An agent whose bundle is taken receives a singleton and hence satisfies EFX.
In Section~\ref{sec:pick} we prove Theorem~\ref{thm:main} given two bounds on the preliminary assignment.
We construct the assignment in Section~\ref{sec:paths} and bound the number of price updates in Section~\ref{sec:potential}.

\section{Preliminaries}\label{sec:prelim}

Let $N=\{1,\ldots,n\}$ be the agents and $M$ the set of $m$ indivisible chores.
Each agent $i$ assigns a nonnegative rational cost $c_i(g)$ to each chore $g$ and an additive cost $c_i(S)=\sum_{g\in S}c_i(g)$ to each $S\subseteq M$.
We use the same summation convention for all vectors indexed by chores.
An allocation $X=(X_1,\ldots,X_n)$ partitions $M$ into possibly empty bundles.
For $\alpha\ge1$, we call $X$ \emph{$\alpha$-EFX} if
\begin{equation}\label{eq:efx}
 c_i(X_i\setminus\{g\})\le \alpha c_i(X_j)
 \qquad(i,j\in N,\ i\ne j,\ g\in X_i).
\end{equation}
We write EFX for $1$-EFX.
The inequality applies even when $c_i(g)=0$ and requires $c_i(X_i\setminus\{g\})=0$ whenever $c_i(X_j)=0$.

Scaling each row of costs by its own positive factor preserves \eqref{eq:efx}, since both sides use the same row.
For a scaled matrix $D$, we use the prices of Qin et al.\ \cite{flow},
$$
 p_g=\min_{i\in N}D_i(g),\qquad q_g=\min\{1,p_g\}.
$$
The \emph{load} $q(S)$ of a bundle $S$ provides a common lower bound on its cost, since $D_i(S)\ge p(S)\ge q(S)$ for every $i$.
A chore is \emph{large} if $p_g\ge1$ and \emph{ordinary} otherwise.
Each large chore contributes exactly one unit of load.

\section{Our Approach}\label{sec:pick}

For $n\ge2$, $m>2n$ and positive costs, $\Balance$ first scales the costs and assigns the chores.
Then $\Pick$ pools the large chores and gives each agent one choice per chore she contributes, however costly that chore may be.
She can take a single chore or a completed bundle, in which case the displaced agent receives a singleton.
To bound her envy we compare the units she takes with those she leaves.
In Section~\ref{sec:bounds} we identify the two bounds needed for this comparison.
We use them to prove the guarantee for $\Pick$ in Section~\ref{sec:choices} and extend it to nonnegative costs in Section~\ref{sec:guarantee}.

\subsection{Bounding Charges and Loads}\label{sec:bounds}

In a preliminary assignment $Y$ at scaled costs $D$, let $R_i$ be the set of ordinary chores in $Y_i$.
The number of large chores in $Y_i$ is agent $i$'s quota $\nu_i$.
Since each large chore entitles $i$ to one choice, it contributes one unit regardless of its cost to her.
This convention applies to both her \emph{charge} $b_i$ and her load $y_i$.
For $R_i$, we use her own cost in $b_i$ and prices in $y_i$, giving
$$b_i=D_i(R_i)+\nu_i,\qquad y_i=p(R_i)+\nu_i=q(Y_i).$$

\begin{property}\label{prop:cert}
For a given $\lambda\ge1$, the assignment $Y$ and the scaling $D$ satisfy
\begin{equation}\label{eq:cert}
  b_i\le\lambda \qquad\text{and}\qquad y_i\ge1\qquad (i\in N).
\end{equation}
\end{property}

The charge bound gives $D_i(R_i)\le\lambda-\nu_i$, while the load bound ensures that each initial unit costs every agent at least one.
Indeed, each unit is either a large chore or a bundle $R_j$ with $\nu_j=0$ and hence $p(R_j)=y_j\ge1$.

\subsection{Completing the Allocation in One Round}\label{sec:choices}

Qin et al.\ \cite[Lemma~3.6]{flow} use up to two packets per agent and two passes.
In Algorithm~\ref{alg:pick} each agent with positive quota takes her $\nu_i$ cheapest units in a single turn.
A completed bundle can change hands several times but always moves intact.

\begin{lemma}\label{lem:finish}
Given $(D,Y)$ satisfying Property~\ref{prop:cert}, $\Pick(D,Y)$ computes a $\lambda$-EFX allocation for $D$ in polynomial time.
\end{lemma}

\begin{algorithm}[!htb]
\caption{$\Pick(D,Y)$ chooses among large chores and completed bundles.}\label{alg:pick}
\small
\begin{algorithmic}[1]
\State Compute $R_i,\nu_i$ for each $i$ from $D,Y$. Pool all large chores as free singletons.
\State Set $X_i\gets R_i$ for every $i$ with $\nu_i=0$ and mark these bundles complete.
\For{each $i$ with $\nu_i>0$ in increasing order}
  \State Treat each free singleton and each complete bundle as a separate unit.
  \State Save the $\nu_i$ cheapest units under $D_i$ in $\mathcal V$, breaking ties by a fixed order.
  \State Remove the selected free singletons from the pool.
  \For{each selected complete bundle $X_j$}
    \State Give $j$ the next free singleton in a fixed order as $X_j$ and remove it from the pool.
  \EndFor
  \State Set $X_i\gets R_i\cup\bigcup_{V\in\mathcal V}V$ and mark it complete.
\EndFor
\State \Return $X$.
\end{algorithmic}
\end{algorithm}

\begin{proof}
Before each turn the number of free singletons equals the sum of the remaining quotas.
If $i$ takes $r$ completed bundles, she needs only $\nu_i-r$ free singletons, leaving at least $r$ for the displaced agents.
Thus each turn reduces both counts by $\nu_i$, so the pool ends empty and every chore has exactly one owner.

Every unit costs each agent at least one throughout, since each new bundle contains a previous unit.
If $i$ has positive quota and keeps her bundle, let $M_i$ be her largest cost among the $\nu_i$ units she chose.
Then
$$
 D_i(X_i)\le D_i(R_i)+\nu_iM_i
 \le (\lambda-\nu_i)+\nu_i M_i\le\lambda M_i,
$$
since $M_i\ge1$ and $\nu_i\le\lambda$.
Since $i$ chose the cheapest units, every unit she left costs her at least $M_i$.
These units include all other completed bundles and all free singletons after her turn.
Later choices move them intact, so each final bundle $X_j$ with $j\ne i$ contains at least one.
Hence $D_i(X_i)\le\lambda D_i(X_j)$ even before removing a chore.

If $i$ has zero quota and keeps $R_i$, she pays at most $\lambda$ and each other bundle costs her at least one.
Any displaced agent ends with a singleton, so removing her only chore leaves zero cost.
Sorting the units in each of at most $n$ turns takes polynomial time.
\end{proof}

\subsection{Deriving the Approximation Guarantee}\label{sec:guarantee}

Suppose $n\ge2$ and $m>2n$.
If each ordinary chore costs its owner at most $h$ times its price for some $h\ge1$, then $b_i\le h y_i$.
A single transfer to an agent of load at most $E$ leaves her with load at most $E+1$, so we aim for a charge bound of $h(E+1)$ with $E$ just below two.
With $K$ from Theorem~\ref{thm:main}, set
\begin{equation}\label{eq:constants}
 \eta=\frac{7}{20K},\qquad E=2-\eta,\qquad
 h=1+\frac{\eta}{200},\qquad \lambda=h(E+1).
\end{equation}
The factor $h$ in $\lambda$ accounts for the cost of assigning ordinary chores, and we allow a second factor of $h$ to handle zero costs.
We will show that $h\lambda=h^2(E+1)\le\alpha_n$.
Choosing $\eta=\Theta(n^{-1/2})$ also keeps the $O(n\eta^2)$ loss in Section~\ref{sec:local} bounded.

\begin{theorem}\label{thm:balance}
For $n\ge2$, $m>2n$ and positive rational costs $a$, $\Balance(a)$ computes a positive row scaling $D$ of $a$ and an integral allocation $Y$ satisfying Property~\ref{prop:cert} with $\lambda=h(E+1)$ in deterministic polynomial time.
\end{theorem}

Sections~\ref{sec:paths} and~\ref{sec:potential} prove this theorem.
To apply it to nonnegative costs, Algorithm~\ref{alg:main} clears denominators in each row to obtain integers $\bar c_i(g)$.
Following Qin et al.\ \cite{flow}, we then set
\begin{equation}\label{eq:perturb}
 a_i(g)=\bar c_i(g)+\frac{h-1}{m}.
\end{equation}

\begin{algorithm}[!htb]
\caption{Computing an $\alpha_n$-EFX allocation for nonnegative rational costs $c$.}\label{alg:main}
\small
\begin{algorithmic}[1]
\State \textbf{if} $n=1$ \textbf{then} \Return $(M)$.
\State \label{line:base}\textbf{if} $m\le 2n$ \textbf{then} \Return the allocation of Qin et al.\ \cite[Algorithm~5, $k=1$]{flow}.
\State Compute \eqref{eq:constants}, clear denominators row by row and form $a$ by \eqref{eq:perturb}.
\State $(D,Y)\gets\Balance(a)$ using Algorithm~\ref{alg:balance}.
\State \Return $\Pick(D,Y)$ using Algorithm~\ref{alg:pick}.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The claim is immediate for one agent, and line~\ref{line:base} of Algorithm~\ref{alg:main} meets the bound by Qin et al.\ \cite[Theorem~4.1, $k=1$]{flow}.
For the remaining inputs, we can clear denominators in polynomial time because their product in each row has polynomial bit length.
By Theorem~\ref{thm:balance} and Lemma~\ref{lem:finish}, we obtain a $\lambda$-EFX allocation $X$ for $D$ in polynomial time.
The same guarantee holds for $a$ since $D$ is a positive row scaling of $a$.

Since \eqref{eq:perturb} adds at most $h-1$ to the cost of any bundle, for $i\ne j$ and $g\in X_i$ we have
$$
 \bar c_i(X_i\setminus\{g\})\le a_i(X_i\setminus\{g\})
 \le \lambda a_i(X_j)\le\lambda\bar c_i(X_j)+\lambda(h-1).
$$
If $\bar c_i(X_j)=0$, then $\eta\le1/20$ gives $\lambda(h-1)<1$, so the nonnegative integer on the left must be zero.
Otherwise $\bar c_i(X_j)\ge1$ and the right side is at most $h\lambda\bar c_i(X_j)$.
Undoing the row scaling preserves both comparisons, and by \eqref{eq:constants} we have
\begin{equation*}
 h\lambda=(3-\eta)(1+\eta/200)^2\le 3-0.96\eta\le 3-\frac{1}{3K}.\qedhere
\end{equation*}
\end{proof}

\section{Balancing Loads by Integral Transfers}\label{sec:paths}

To construct $(D,Y)$ in Theorem~\ref{thm:balance}, we first bound charges by an upper search $\HH$ and then raise small loads by a lower search $\LL$ that preserves the charge bound.
At fixed prices (Section~\ref{sec:fixed}), either search can fail and return a set of agents called a \emph{cut}.
We use the cut to decide which prices to raise and which bundles to retain (Section~\ref{sec:algorithm}).
We then verify that both bounds hold at the same prices (Section~\ref{sec:merge}).

\subsection{Transferring Chores at Fixed Prices}\label{sec:fixed}

At fixed costs $D$, we assign $G\subseteq M$ to $U\subseteq N$.
Prices use all of $N$, but each chore in $G$ must have a minimizer in $U$.
Every agent in $U$ is eligible for a large chore.
For an ordinary chore $g$, agent $i$ is eligible exactly when $D_i(g)\le\rho p_g$.
For each chore we draw an arc labeled by that chore between its owner and each other eligible agent.
The directions in Table~\ref{tab:paths} differ because a source in $\HH$ seeks a recipient and a source in $\LL$ seeks a donor.

\begin{table}[!htb]
\centering
\caption{Search directions for a chore owned by $a$ with eligible recipient $b$.}\label{tab:paths}
\small
\begin{tabular}{@{}cccccl@{}}
\toprule
Search & $\rho$ & Arc & Source $i$ & Target $j$ & First move\\
\midrule
$\HH$ & $h$ & $a\to b$ & $y_i>E+1$ & $y_j\le E$ & $i$ gives a chore\\
$\LL$ & $7/5$ & $b\to a$ & $y_i<1$ & $y_j\ge 2$ & $i$ takes a chore\\
\bottomrule
\end{tabular}
\end{table}

Before assigning chores, $\HH$ checks for a full unit of excess load.
\begin{equation}\label{eq:priority}
 \text{If }q(G)\ge E|U|+1,\quad\text{return the set }U\text{ for a price update.}
\end{equation}
We use this test even when loads of at most $E+1$ are feasible, since it lets us stop increasing the trial mass in Section~\ref{sec:local}.
If the test fails, $\HH$ assigns each chore to an eligible agent by a fixed rule.
The lower search skips \eqref{eq:priority} and starts from a given eligible assignment.

In either search, we return the current assignment if there are no sources.
Otherwise we run breadth-first search from all sources, breaking ties in a fixed order.
If no target is reachable, we return the assignment and the reachable set, including the sources, as a cut.
If a target is reachable, we transfer only the chore on the first arc of a shortest path to a target, rebuild the graph and repeat.
In \ref{app:search} we use the distances to the nearest target to bound the number of transfers.

\begin{lemma}\label{lem:search}
Both searches take polynomially many transfers.
\begin{enumerate}
\item If $\HH$ succeeds, then $b_i\le\lambda$ for every $i\in U$.
If it returns a cut $S$, there is a set $G_S\subseteq G$ with
\begin{equation}\label{eq:upper}
 q(G_S)\ge E|S|+1
\end{equation}
whose eligible recipients in $U$ all lie in $S$.
If $S\ne U$, every chore of $G_S$ is ordinary.
\item If $\LL$ starts with $b_i\le\lambda$ for every $i\in U$, this bound persists.
On success every load is at least one.
If $\LL$ returns a cut $B$, write $I=\bigcup_{i\in B}Y_i$.
Every chore in $G$ with an eligible recipient in $B$ belongs to $I$, and
\begin{equation}\label{eq:lower}
 y_i<2\ (i\in B),\qquad q(I)<2|B|-1,\qquad
 |\{g\in I:p_g\ge 1\}|\le |B|-1.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} If $\HH$ succeeds, all loads are at most $E+1$, so eligibility gives $b_i\le h y_i\le\lambda$.
If \eqref{eq:priority} returns $S=U$, we take $G_S=G$.
For a cut found by breadth-first search, let $G_S$ consist of the chores held by $S$.
No arc leaves $S$, so all eligible recipients in $U$ of these chores lie in $S$.
In particular, a proper cut holds no large chore.
Since $S$ contains a source and no target, one load exceeds $E+1$ and all others exceed $E$, giving \eqref{eq:upper}.

\emph{(2)} In $\LL$ the recipient starts with load below one and gains at most one unit.
Hence $b_i\le(7/5)y_i<14/5<\lambda$ after the transfer, and the donor's charge can only decrease.
On success no load is below one.
If $\LL$ returns $B$, no arc leaves $B$, so every chore with an eligible recipient in $B$ belongs to $I$.
All loads in $B$ are below two and a source has load below one.
Thus $q(I)<2|B|-1$, and each agent in $B$ holds at most one large chore while a source holds none.
\end{proof}

\subsection{Choosing Which Prices to Raise}\label{sec:algorithm}

Algorithm~\ref{alg:balance} maintains positive weights $v_i$ and unscaled prices $r_g(v)=\min_i v_i a_i(g)$.
Each outer iteration starts by choosing $s>0$ to give average load $E$,
\begin{equation}\label{eq:water}
 D_i(g)=s v_i a_i(g),\qquad p_g=s r_g(v),\qquad
 \sum_{g\in M}\min\{1,p_g\}=nE.
\end{equation}
Since all costs are positive, the sum increases continuously and strictly with $s$ until it reaches $m>nE$.
To find the unique scale, we order the chores by decreasing $r_g(v)$ and test which $t<nE$ gives exactly $t$ capped prices at $s=(nE-t)/\sum_{j>t}r_{g_j}(v)$.
At a restart we keep only the updated weights and recompute $s$.

For a global upper cut $S$, the chores in \eqref{eq:upper} have total load at least $E|S|+1$ and are eligible only in $S$.
Multiplying the weights in $S$ by $h$, written $v_S\gets h v_S$, raises their prices by the same factor at the old scale.
This unit of excess load suffices for progress (Section~\ref{sec:direct}).
For a lower cut $B$ with chores $I$, we would like to apply the same argument to $C=N\setminus B$ and $J=M\setminus I$.
But \eqref{eq:lower} gives only
\begin{equation}\label{eq:obstacle}
 q(J)=nE-q(I)>E|C|+1-\eta|B|.
\end{equation}
At a target of two, $C$ would have a full unit of excess load.
At $2-\eta$, even a deficit is possible.

We therefore keep the bundles in $B$ and rerun $\HH$ on $C,J$ at temporary prices
\begin{equation}\label{eq:temporary}
 D'_i(g)=u_iD_i(g),\qquad P_g=\min_i D'_i(g),\qquad w_g=\min\{1,P_g\}.
\end{equation}
Initially $u_i=A=1/T$ for every agent, where $T=1-\eta$.
With this choice, the complement of any cut returned by the final lower search has a full unit of excess load at the old prices (Lemma~\ref{lem:immediate}).
We increase only the multipliers in $C$ thereafter.
If the local search succeeds, as it does immediately when $C=J=\varnothing$, we merge the assignments and run $\LL$ at the new prices.
If a multiplier reaches $4/3$ first, we keep the increases on $C$ alone and restart.

\begin{algorithm}[!htb]
\caption{$\Balance(a)$ computes a scaling and assignment satisfying Property~\ref{prop:cert}.}\label{alg:balance}
\small
\begin{algorithmic}[1]
\State Use \eqref{eq:constants}, set $A\gets 1/(1-\eta)$ and initialize $v\gets\one$.
\Loop
  \State \label{line:global}Compute $D,p,q$ by \eqref{eq:water} and run $\HH$ on $N,M$.
  \State \label{line:direct}\textbf{if} $\HH$ returns a cut $S$ \textbf{then} set $v_S\gets h v_S$ and restart the outer loop.
  \State Run $\LL$ on $N,M$ at $D$ starting from the assignment returned by $\HH$.
  \State \textbf{if} $\LL$ succeeds with assignment $Y$ \textbf{then} \Return $(D,Y)$.
  \State Let $B$ be the returned cut, $I$ its chores, $C=N\setminus B$ and $J=M\setminus I$.
  \State Retain the bundles of $B$ and set $u_i\gets A$ for every $i\in N$.
  \Loop
    \State Compute $D',P,w$ by \eqref{eq:temporary} and run $\HH$ on $C,J$ at $D'$.
    \If{the local search succeeds}
      \State Merge its assignment with the retained bundles and exit the inner loop.
    \EndIf
    \State For the returned cut $S$, set $u_S\gets h u_S$.
    \If{$\max_i u_i\ge 4/3$}
      \State \label{line:commit}Set $v_i\gets u_i v_i$ for $i\in C$ and restart the outer loop.
    \EndIf
  \EndLoop
  \State \label{line:merge}Run $\LL$ on $N,M$ at $D'$ starting from the merged assignment.
  \State \textbf{if} $\LL$ succeeds with assignment $Y$ \textbf{then} \Return $(D',Y)$.
  \State \label{line:restart}For the returned cut $R$, discard $u$ and set $v_{N\setminus R}\gets h v_{N\setminus R}$.
\EndLoop
\end{algorithmic}
\end{algorithm}

\subsection{Merging the Assignments}\label{sec:merge}

The local search assigns $J$ only to agents in $C$, but prices still depend on all agents.
We must check that $C$ still contains a minimizer for each such chore and that the bundles retained by $B$ remain eligible for the last lower search.

\begin{lemma}\label{lem:combine}
Every search in Algorithm~\ref{alg:balance} admits an eligible initial assignment.
Whenever the algorithm returns, its output satisfies Property~\ref{prop:cert}.
\end{lemma}

\begin{proof}
The global upper search can assign each chore to a minimizer.
Since $h<7/5$, every assignment it returns is eligible for $\LL$.
If $\LL$ returns $B$, Lemma~\ref{lem:search} excludes every agent in $B$ from eligibility for any $g\in J$.
Thus, for each $g\in J$,
\begin{equation}\label{eq:separate}
 p_g<1,\qquad D_i(g)>(7/5)p_g\quad(i\in B).
\end{equation}
Each local increase starts below $4/3$ and multiplies $u_i$ by at most $h$, so
\begin{equation}\label{eq:range}
 A\le u_i\le (4/3)h<7/5.
\end{equation}
An old minimizer of $g\in J$ lies in $C$ and now incurs cost at most $(4/3)h p_g$.
By \eqref{eq:separate}, this is less than the cost to any agent in $B$, even if we reset the multipliers on $B$ to one.
Every local upper search can therefore assign each chore in $J$ to a minimizer in $C$.

When the local search succeeds, the bundles in $C$ satisfy the charge bound and are eligible for $\LL$.
For $i\in B$, the old charge was at most $(7/5)y_i<14/5$.
Each old large chore still contributes one, and each old ordinary chore contributes at most $A D_i(g)$, even if it becomes large, since then $1\le P_g\le A D_i(g)$.
Thus the new charge is below $(14/5)A\le56/19<2.95\le\lambda$.
A chore that stays ordinary remains eligible because $D'_i(g)=A D_i(g)$ and $P_g\ge A p_g$.
We may therefore start $\LL$ from the merged assignment.
Whichever lower search succeeds, Lemma~\ref{lem:search} gives \eqref{eq:cert} at the prices used by that search.
\end{proof}

\section{Bounding the Running Time}\label{sec:potential}

By Lemma~\ref{lem:combine}, it remains to prove that $\Balance$ terminates in polynomial time.
Only the weights $v$ survive a restart, so we measure progress by a potential that depends on $v$ alone.
Table~\ref{tab:restarts} lists the possible changes from $v$ to $v^+$.
In Section~\ref{sec:time} we show that a gain of $\log h$ per restart suffices.
We prove this bound for direct updates in Section~\ref{sec:direct} and for a sequence of local updates in Section~\ref{sec:local}.

\begin{table}[!htb]
\centering
\caption{Weight changes at a restart of Algorithm~\ref{alg:balance}.}\label{tab:restarts}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Trigger & Agents updated & $v_i^+/v_i$ & Gain proved in\\
\midrule
Global upper cut $S$ (line~\ref{line:direct}) & $S$ & $h$ & Lemma~\ref{lem:immediate}\\
Final lower cut $R$ (line~\ref{line:restart}) & $N\setminus R$ & $h$ & Lemma~\ref{lem:immediate}\\
Local threshold $4/3$ (line~\ref{line:commit}) & $C$ & $u_i$ & Lemma~\ref{lem:commit}\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Bounding the Number of Restarts}\label{sec:time}

To measure progress, we want a price increase to contribute in proportion to the chore's load.
For $p>0$, let $F(x,p)=x(1+\log(p/x))$ for $x>0$ and $F(0,p)=0$, with natural logarithms.
Since $F(x,hp)-F(x,p)=x\log h$, we distribute a total mass of $nE$ among the chores, allowing at most one unit per chore, and define
\begin{equation}\label{eq:potential}
 \Phi(v)=\max_{\substack{0\le z_g\le 1\\ z(M)=nE}}
 \sum_{g\in M} F(z_g,r_g(v))-E\sum_{i\in N}\log v_i.
\end{equation}
The maximizer is the vector of capped prices $q$ (Lemma~\ref{lem:trial}).
At $z=q$, each price multiplied by $h$ contributes $\log h$ per unit of load, while each weight multiplied by $h$ costs $E\log h$.
One unit of excess load therefore suffices for a net gain of $\log h$.
Our potential \eqref{eq:potential} rescales $\Psi$ in Qin et al.\ \cite[Eq.~(13)]{flow}.
With their cap $\beta=1/E$ and $z=Ex$, we have $\Phi=E\Psi+nE(1-\log E)$ at the same base prices.
Since the algorithm never evaluates $\Phi$, we use exact rational arithmetic in \ref{sec:implementation}, even for larger updates on a grid.

\begin{lemma}\label{lem:complexity}
If every restart raises $\Phi$ by at least $\log h$, then $\Balance(a)$ terminates in time polynomial in the binary encoding length of $a$.
\end{lemma}

\begin{proof}
Let $a_{\min}$ and $a_{\max}$ be the smallest and largest costs in $a$, and set $\mu=nE/m<1$.
The uniform vector $z_g=\mu$ gives $\Phi(\one)\ge nE(1+\log(a_{\min}/\mu))$.
For arbitrary $v$, write $v_*=\min_i v_i$.
Since $r_g(v)\le v_*a_{\max}$, concavity in the first argument gives
$$\Phi(v)\le mF(\mu,v_*a_{\max})-E\sum_i\log v_i
 \le nE(1+\log(a_{\max}/\mu)).$$
The last step uses $\sum_i\log v_i\ge n\log v_*$ to cancel the term in $\log v_*$.
Dividing the difference between the two bounds by $\log h$ limits the number of restarts to
\begin{equation}\label{eq:iterations}
 \frac{nE\log(a_{\max}/a_{\min})}{\log h}.
\end{equation}

To count the searches between restarts, observe that each local update multiplies at least one $u_i$ by $h$.
Starting at $A$, a coordinate can increase at most $\lceil\log((4/3)/A)/\log h\rceil$ times in one iteration.
Since $1/\log h=O(K)$ and $\log(a_{\max}/a_{\min})$ is at most linear in the input length, \eqref{eq:iterations} gives polynomially many searches in total.
By Lemma~\ref{lem:search}, each search takes polynomially many transfers, each requiring only a breadth-first search and a change of owner.
Every weight is a product of polynomially many copies of $A$ and $h$, so recomputing $s$ by \eqref{eq:water} keeps the bit lengths of prices and their sums polynomial.
We can therefore make all comparisons exactly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:balance}]
By Lemmas~\ref{lem:immediate} and~\ref{lem:commit} below, each restart in Table~\ref{tab:restarts} increases $\Phi$ by at least $\log h$.
Lemma~\ref{lem:complexity} therefore gives polynomial running time.
Both possible outputs use a positive row scaling of $a$, and Lemma~\ref{lem:combine} gives Property~\ref{prop:cert} at that scaling.
\end{proof}

\subsection{Using Excess Load for Direct Updates}\label{sec:direct}

A restart can change the normalizing scale in \eqref{eq:water}.
To isolate the effect of the weight update $v\to v^+$, we evaluate both sets of prices at the old scale $s$.
The new optimum is at least the value of any feasible trial vector $z$.

\begin{lemma}\label{lem:trial}
The vector $q$ of \eqref{eq:water} attains the maximum in \eqref{eq:potential}.
For any update $v\to v^+$ and any feasible $z$ in \eqref{eq:potential},
\begin{equation}\label{eq:trial}
 \Phi(v^+)-\Phi(v)\ge
 \sum_g\bigl[F(z_g,p_g^+)-F(q_g,p_g)\bigr]
 -E\sum_i\log\frac{v_i^+}{v_i},
\end{equation}
where $p_g^+=s r_g(v^+)$ uses the old scale $s$.
\end{lemma}

\begin{proof}
Replacing $r_g$ by $s r_g$ adds $z_g\log s$ to each summand, hence $nE\log s$ to the objective for every feasible vector.
This constant cancels when we compare the two optima at the same scale.
At the old scaled prices, $\partial F(x,p_g)/\partial x=\log(p_g/x)$, so $q_g=\min\{1,p_g\}$ maximizes each summand on $[0,1]$.
Since $q$ is feasible by \eqref{eq:water}, we obtain \eqref{eq:trial} by using $q$ at $v$ and testing $z$ at $v^+$.
\end{proof}

Suppose we multiply $v_S$ by $h$ and a set $G$ of chores satisfies
$q(G)\ge E|S|+1$ and $D_i(g)>h p_g$ for every $g\in G$, $i\notin S$.
Every minimizer for $g\in G$ lies in $S$ and remains a minimizer, so $p_g^+=h p_g$.
No other price decreases.
Taking $z=q$ in \eqref{eq:trial} gives
\begin{equation}\label{eq:direct}
 \Phi(v^+)-\Phi(v)\ge \bigl(q(G)-E|S|\bigr)\log h\ge\log h.
\end{equation}

\begin{lemma}\label{lem:immediate}
A restart following a cut of the global upper search or the last lower search increases $\Phi$ by at least $\log h$.
\end{lemma}

\begin{proof}
We check the load and price conditions in \eqref{eq:direct} for each type of cut.
For a global upper cut $S$, we have $S\ne N$ since $q(M)=nE$ and \eqref{eq:upper} holds.
By Lemma~\ref{lem:search}, the chores in $G_S$ are ordinary and have no eligible recipient outside $S$.
Thus $D_i(g)>h p_g$ for every $g\in G_S$ and $i\notin S$, so we may take $G=G_S$.

For the final lower cut $R$, let $G_R$ be the chores held by $R$ at the end of the search.
We first translate the deficit on $G_R$ at the temporary prices into a deficit at the old prices.
By \eqref{eq:range}, $P_g\ge A p_g$, so $p_g\le T P_g$.
Thus $q_g\le T w_g$ if $P_g<1$, while $q_g\le1=T+\eta$ otherwise.
In either case,
$$q_g\le T w_g+\eta\ind_{\{P_g\ge1\}}.$$
By \eqref{eq:lower}, $w(G_R)<2|R|-1$ and at most $|R|-1$ terms need the correction $\eta$.
Summing and using $2T+\eta=E$ gives
\begin{equation}\label{eq:olddeficit}
 q(G_R)<T(2|R|-1)+\eta(|R|-1)=E|R|-1.
\end{equation}
Since $q(M)=nE$, it follows that $R\ne N$ and the complementary set $G=M\setminus G_R$ has load greater than $E|N\setminus R|+1$.

It remains to check the price condition for this same set $G$.
No agent in $R$ is eligible for a chore in $G$ at the temporary prices.
If $D_i(g)\le h p_g$ for some $i\in R$ and $g\in G$, then $u_i\le (4/3)h$ and $P_g\ge A p_g$ give
$$D'_i(g)\le (4/3)h^2p_g<(7/5)P_g,$$
so $i$ would be eligible to receive $g$, a contradiction.
Hence \eqref{eq:direct} applies to $S=N\setminus R$.
\end{proof}

\subsection{Limiting the Loss from Local Updates}\label{sec:local}

When a multiplier reaches $4/3$, line~\ref{line:commit} sets $v_i^+=u_i v_i$ on $C$ and keeps $v_i^+=v_i$ on $B$.
The direct argument may fail because the old load of $J$ can fall short of $E|C|+1$ by \eqref{eq:obstacle}.
To apply \eqref{eq:trial}, we let the trial mass on $J$ grow with the temporary prices and remove the same amount from $I$.
This redistribution affects only the trial vector, so the bundles of $B$ remain intact throughout the local search.

\begin{lemma}\label{lem:commit}
A restart at the threshold $4/3$ increases the potential by at least
\begin{equation}\label{eq:progress}
 \log(4/3)-\frac{2\eta^2 n}{1-\eta}>\log h.
\end{equation}
\end{lemma}

To bound the mass we need to move, recall from \eqref{eq:separate} that every chore in $J$ was ordinary.
Thus $J$ starts with mass $Q=p(J)=q(J)$.
Writing $d=E|C|-Q=q(I)-E|B|$, we obtain from \eqref{eq:obstacle} that the shortfall from one unit of excess satisfies
\begin{equation}\label{eq:shortfall}
 d+1<\eta|B|.
\end{equation}
Once the trial mass on $J$ reaches $E|C|+1$, it suffices for any subsequent update on all of $C$.
We leave the mass unchanged if $Q$ already meets this target, so in all cases we stop increasing it at
\begin{equation}\label{eq:limit}
 L_*=\max\{Q,E|C|+1\}.
\end{equation}

Starting with $z_g=q_g$ on $J$, we follow the capped prices $w$ at each step, including the initial increase by $A$, until the total mass reaches $L_*$.
If a step would overshoot $L_*$, we interpolate between the old and new capped prices with the same coefficient for every chore in $J$.
Once the total reaches $L_*$, we keep these coordinates fixed.
Since prices never decrease, at every step we have
$$q_g\le z_g\le w_g\quad(g\in J),\qquad z(J)=\min\{w(J),L_*\}.$$
We complete $z$ on $I$ only at the end, when we apply \eqref{eq:trial}.

\begin{example}\label{ex:whole}
Consider seven chores partitioned into groups of sizes $1,3,3$, one group for each of three agents.
The first chore has price $0.98$ and the other six have price $487/600$ each.
For $g$ in group $i$, let $D_i(g)=p_g$ and $D_j(g)=5p_g$ for $j\ne i$, so initially only $i$ is eligible for $g$.
The loads are $0.98,2.435,2.435$, summing to $3E$ for $E=1.95$.
Since agent 1 cannot take another chore, the first lower search returns $B=\{1\}$.

The remaining chores have mass $Q=4.87$, just short of $L_*=2E+1=4.90$.
At $A=20/19$ each agent in $C$ still has load $2.435A<2.95$ under the original assignment, yet $w(J)=4.87A>4.90$.
Thus \eqref{eq:priority} selects all of $C$ at this and every subsequent update.
As Figure~\ref{fig:trial} shows, the six equal prices reach the cap at the common multiplier $u=600/487$, but the trial mass on $J$ stops growing after a transfer of only $4.90-4.87=0.03$ units from $I$.
\end{example}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
  \pgfmathsetmacro{\initial}{33/19}
  \pgfmathsetmacro{\capx}{33*113/487}
  \pgfmathsetmacro{\stopx}{33*3/487}
  \pgfmathsetmacro{\base}{2.1*(4.87-4.61)}
  \pgfmathsetmacro{\flat}{2.1*(4.90-4.61)}
  \pgfmathsetmacro{\topval}{2.1*(6-4.61)}
  \pgfmathsetmacro{\atA}{2.1*(4.87*20/19-4.61)}
  \draw[thin,black!65,->] (0,0) -- (11.6,0) node[right] {$u$};
  \draw[thin,black!65,->] (0,0) -- (0,3.28);
  \draw[densely dotted,black!60] (0,\topval) -- (\capx,\topval) -- (\capx,0);
  \draw[densely dotted,black!60] (\initial,0) -- (\initial,\atA);
  \draw[densely dotted,black!60] (11,0) -- (11,\topval);
  \foreach \x/\lbl in {0/{1},\initial/{A},\capx/{600/487},11/{4/3}} {
    \draw[black!65] (\x,0) -- ++(0,-.08) node[below,text=black] {$\lbl$};
  }
  \draw[ink,very thick] (0,\base) -- (\capx,\topval) -- (11,\topval);
  \draw[black,thick,dashed] (0,\base) -- (\stopx,\flat) -- (11,\flat);
  \fill[ink] (\initial,\atA) circle (1.7pt);
  \fill (\initial,\flat) circle (1.7pt);
  \node[left] at (0,\base) {$4.87$};
  \node[left] at (0,\topval) {$6$};
  \node[ink,above] at (3.1,2.29) {$w(J)=\min\{4.87u,6\}$};
  \node[above] at (5.3,.66) {$z(J)=4.90$};
\end{tikzpicture}
\caption{Total capped price (solid) and trial mass (dashed) in Example~\ref{ex:whole}.}\label{fig:trial}
\end{figure}

\begin{lemma}\label{lem:outside}
When $\max_i u_i$ first reaches or exceeds $4/3$, the trial coordinates on $J$ satisfy
\begin{equation}\label{eq:outside}
 \sum_{g\in J}\bigl[F(z_g,p_g^+)-F(q_g,p_g)\bigr]
 -E\sum_{i\in C}\log u_i
 \ \ge\ \log(4/3)-(d+1)\log A.
\end{equation}
\end{lemma}

\begin{proof}
For $0\le x\le x'\le P'$ and $0<P\le P'$, monotonicity of $F(\cdot,P')$ on $[0,P']$ gives
\begin{equation}\label{eq:gain}
 F(x',P')-F(x,P)\ge F(x,P')-F(x,P)=x\log(P'/P).
\end{equation}
By \eqref{eq:separate} and \eqref{eq:range}, every minimizer for a chore in $J$ lies in $C$ even after we reset the multipliers on $B$ to one.
Thus $P_g=p_g^+$ on $J$ at the restart.
For each chore in $J$ we apply \eqref{eq:gain} at every step with $x$ and $x'$ equal to its trial coordinates before and after the step.
This is valid because the coordinates never decrease and each is at most the corresponding capped price.
Summing over the steps, we obtain a bound on the change from $F(q_g,p_g)$ to $F(z_g,p_g^+)$.
The initial increase multiplies every price on $J$ by $A$, so after subtracting the weight term for $C$ we gain at least
$$(Q-E|C|)\log A=-d\log A.$$
For each subsequent update on $S\subseteq C$, we need chores of trial mass at least $E|S|+1$ whose prices rise by a factor of $h$.
We distinguish two cases according to the total capped price just before the update.

\emph{Case 1.} If $w(J)<E|C|+1$, then $z=w$ on $J$ and $S\ne C$ by \eqref{eq:upper}.
By Lemma~\ref{lem:search}, the ordinary chores in $G_S$ have $z(G_S)=w(G_S)\ge E|S|+1$.
For each $g\in G_S$ every agent in $C\setminus S$ has cost above $hP_g$, so the minimizers in $S$ remain minimizers at the new price $hP_g$.

\emph{Case 2.} If $w(J)\ge E|C|+1$, the trial mass may already have stopped growing.
For a proper cut, $w(G_S)\ge E|S|+1$ alone would no longer guarantee $z(G_S)\ge E|S|+1$.
Under \eqref{eq:priority} we update $S=C$, so every price on $J$ rises by the factor $h$ and $z(J)\ge E|C|+1$.

In either case all other prices are nondecreasing, so by \eqref{eq:gain} the net gain is at least
$$(E|S|+1)\log h-E|S|\log h=\log h.$$
With $t$ such updates, $Ah^t\ge\max_i u_i\ge4/3$, so including the initial step gives
\begin{equation*}
 -d\log A+t\log h\ge\log(4/3)-(d+1)\log A.\qedhere
\end{equation*}
\end{proof}

To complete $z$ we must remove from $I$ the mass added to $J$.
For ordinary chores, the derivative of $F(x,p_g)$ vanishes at $x=q_g=p_g$, so the loss is quadratic in the reduction.
By \eqref{eq:lower} we can spread the reduction over enough ordinary chores.

\begin{proof}[Proof of Lemma~\ref{lem:commit}]
By \eqref{eq:limit}, we must remove $\Delta=z(J)-Q\le\max\{0,d+1\}$.
If $\Delta=0$, we keep $z_g=q_g$ on $I$ and incur no loss.
Suppose now that $\Delta>0$, so $d+1>0$.
Let $I_0=\{g\in I:p_g<1\}$ and $U_0=p(I_0)$.
By \eqref{eq:lower}, at most $|B|-1$ chores in $I$ were large, so
\begin{equation}\label{eq:reserve}
 U_0\ge q(I)-(|B|-1)=(1-\eta)|B|+d+1>(1-\eta)|B|.
\end{equation}
By \eqref{eq:shortfall}, $r=\Delta/U_0<\eta/(1-\eta)<1$.
Setting $z_g=(1-r)p_g$ on $I_0$ and $z_g=q_g$ elsewhere on $I$ removes exactly $rU_0=\Delta$, so $z$ is feasible for \eqref{eq:trial}.

Since prices never decrease, we can bound the loss at the old prices.
Substituting for $z_g$ and using $\log(1-r)\le-r$ gives
\begin{align}
 \sum_{g\in I}\bigl[F(q_g,p_g)-F(z_g,p_g^+)\bigr]
 &\le U_0\bigl[r+(1-r)\log(1-r)\bigr]\notag\\
 &\le U_0r^2=\frac{\Delta^2}{U_0}
 \le \frac{\eta^2 |B|}{1-\eta}.\label{eq:loss}
\end{align}
The last step uses $\Delta<\eta|B|$ from \eqref{eq:shortfall} and the lower bound on $U_0$ in \eqref{eq:reserve}.
The same bound holds for $\Delta=0$.
For the remaining term in \eqref{eq:outside}, $\log A\le A-1$ gives
$$(d+1)\log A\le \eta |B|\log A\le \frac{\eta^2|B|}{1-\eta}.$$
Combining Lemma~\ref{lem:outside} and \eqref{eq:loss} in \eqref{eq:trial} with $|B|\le n$ gives the first bound in \eqref{eq:progress}.
Finally, $\eta^2 n\le49/400$, $\eta\le1/20$ and $\log(4/3)\ge 2/7$ give
$$\log(4/3)-\frac{2\eta^2 n}{1-\eta}
 \ge \frac{2}{7}-\frac{49}{190} > \frac{\eta}{200}\ge\log h.$$
Here the logarithm bound follows from $\log x\ge 2(x-1)/(x+1)$ for $x\ge 1$.
\end{proof}

\section{Conclusion and Open Problems}\label{sec:end}

When the first lower search fails, we retain the bundles of the agents it reaches and rebalance the rest.
This gives a polynomial-time EFX approximation of $3-\Theta(n^{-1/2})$.
Can we achieve $3-\delta_n$ in polynomial time with $\delta_n\to0$ and $\sqrt n\,\delta_n\to\infty$?
One approach is to analyze how often the $O(n\eta^2)$ loss in Lemma~\ref{lem:commit} can recur over successive restarts.
For a fixed gap below three, we conjecture the following.

\begin{conjecture}\label{conj:hardness}
For every fixed rational $\delta\in(0,1]$, computing a complete $(3-\delta)$-EFX allocation of indivisible chores with nonnegative rational additive costs is $\mathrm{PPAD}$-hard.
\end{conjecture}

The search problem belongs to $\mathrm{PPAD}$ for every such $\delta$.
Finding an allocation and supporting prices such that the allocation is EF1 at those prices is $\mathrm{PPAD}$-complete \cite[Theorem~6(ii)]{supportedPPAD}.
For positive costs, Garg and Murhekar \cite[Lemma~3 and Theorem~3]{two} convert any such allocation into a $2$-EFX allocation in polynomial time.
For nonnegative costs and $m>0$, we clear denominators row by row to obtain $\bar c$ and add $1/(3m)$ to each entry.
Since this increases each bundle's cost by at most $1/3$, a $2$-EFX allocation $X$ for the perturbed costs satisfies
$$\bar c_i(X_i\setminus\{g\})\le 2\bar c_i(X_j)+2/3
\qquad(i\ne j,\ g\in X_i).$$
By integrality we may drop the $2/3$ term, and undoing the row scaling preserves $2$-EFX.
Since $2\le 3-\delta$, this proves membership.

Can we encode the constraints on supporting prices in the EFX comparisons themselves?
A reduction in this direction would have to recover a solution to the price problem from \emph{any} $(3-\delta)$-EFX allocation of the constructed instance.
It would prove Conjecture~\ref{conj:hardness} and hence establish $\mathrm{PPAD}$-completeness.

\section*{Declaration of Generative AI Use}
OpenAI's ChatGPT and Codex were used to develop the algorithm, its proof and the reference implementation, and to draft and edit the manuscript.

\appendix
\section{Bounding the Number of Transfers}\label{app:search}

In either search of Lemma~\ref{lem:search}, the target set can only shrink.
In $\HH$ the donor retains load above $E$, and in $\LL$ the recipient remains below two.
To see how the distances to this set change, let $\ell_i$ be the distance from $i$ to the nearest target before a transfer, with $\ell_i=n+1$ for unreachable agents.
If $a\to b$ is the first arc of the chosen path, then $\ell_a=\ell_b+1$.

We claim that every arc $i\to j$ after the transfer satisfies $\ell_i\le1+\ell_j$ in the old distances.
For this comparison we include self-loops at eligible owners.
In $\HH$ the arcs of the moved chore change from $a\to j$ to $b\to j$, decreasing the left side by one.
In $\LL$ they change from $i\to b$ to $i\to a$, increasing the right side by one.
All other arcs persist, so the inequality holds along any new path to a remaining target.
Since that target had old distance zero, the path is at least as long as the old distance of its starting agent.

Thus the distances never decrease and their sum can increase at most $n(n+1)$ times.
While all distances stay fixed, each transfer changes $\sum_i |Y_i|\ell_i$ by $-1$ in $\HH$ and by $+1$ in $\LL$.
This integer lies between zero and $(n+1)m$, so each interval of fixed distances has polynomial length.

\section{Implementation Details}\label{sec:implementation}

The Python implementation uses exact rational arithmetic.
To initialize $\HH$, we process chores in order of nonincreasing capped price and assign each to a least-loaded eligible agent.
To reduce the number of updates, we replace a step of size $h$ by the largest admissible multiplier $\gamma=1+j(h-1)$ for an integer $j\ge1$.
For a direct update we require $\gamma\le4/3$, and for a local update on $S$ we require
$$\gamma\le \max\left\{h,\frac{4/3}{\max_{i\in S}u_i}\right\}.$$
For a proper cut we also stop at the first tie with an agent outside the updated set for any chore used to justify the update.
We compute these ties at the old global prices for direct updates and at the current temporary prices among agents in $C$ for local updates.

The strict eligibility inequalities in the proofs ensure that $\gamma=h$ is always admissible.
Up to the first tie, the designated prices increase by exactly the chosen factor, and the bounds on $\gamma$ preserve \eqref{eq:range}.
We can therefore use $\log\gamma$ in place of $\log h$ for that step.
In Lemma~\ref{lem:outside} the sum of the step logarithms is at least $\log((4/3)/A)$ when the threshold is reached.
The grid has polynomially many points and all chosen multipliers have polynomial encoding length.

\begin{thebibliography}{10}
\expandafter\ifx\csname url\endcsname\relax
  \def\url#1{\texttt{#1}}\fi
\expandafter\ifx\csname urlprefix\endcsname\relax\def\urlprefix{URL }\fi
\expandafter\ifx\csname href\endcsname\relax
  \def\href#1#2{#2} \def\path#1{#1}\fi

\bibitem{overview}
H.~Guo, W.~Li, B.~Deng, A survey on fair allocation of chores, Mathematics 11~(16) (2023) 3616.
\newblock \href {https://doi.org/10.3390/math11163616} {\path{doi:10.3390/math11163616}}.

\bibitem{lg}
R.~J. Lipton, E.~Markakis, E.~Mossel, A.~Saberi, On approximately fair allocations of indivisible goods, in: Proceedings of the 5th ACM Conference on Electronic Commerce, ACM, 2004, pp. 125--131.
\newblock \href {https://doi.org/10.1145/988772.988792} {\path{doi:10.1145/988772.988792}}.

\bibitem{bud}
E.~Budish, The combinatorial assignment problem: Approximate competitive equilibrium from equal incomes, Journal of Political Economy 119~(6) (2011) 1061--1103.
\newblock \href {https://doi.org/10.1086/664613} {\path{doi:10.1086/664613}}.

\bibitem{bhaskar}
U.~Bhaskar, A.~R. Sricharan, R.~Vaish, On approximate envy-freeness for indivisible chores and mixed resources, in: Approximation, Randomization, and Combinatorial Optimization. Algorithms and Techniques ({APPROX/RANDOM} 2021), Vol. 207 of LIPIcs, Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik, 2021, pp. 1:1--1:23.
\newblock \href {https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2021.1} {\path{doi:10.4230/LIPIcs.APPROX/RANDOM.2021.1}}.

\bibitem{he}
W.~He, B.~Tao, \href{https://arxiv.org/abs/2606.08872}{{EFX} for additive chores: Nonexistence, {Pareto} incompatibility, and bi-valued existence}, arXiv:2606.08872 (2026).
\newline\urlprefix\url{https://arxiv.org/abs/2606.08872}

\bibitem{two}
J.~Garg, A.~Murhekar, Existence of 2-{EFX} allocations of chores, Proceedings of the AAAI Conference on Artificial Intelligence 40~(20) (2026) 16922--16929.
\newblock \href {https://doi.org/10.1609/aaai.v40i20.38738} {\path{doi:10.1609/aaai.v40i20.38738}}.

\bibitem{flow}
G.~Qin, Q.~Fang, M.~Li, W.~Liu, X.~Chen, \href{https://arxiv.org/abs/2611.07468v1}{Polynomial-time approximate {EFX} for chores via flow and matching}, arXiv:2611.07468v1 (2026).
\newline\urlprefix\url{https://arxiv.org/abs/2611.07468v1}

\bibitem{mirror}
A.~Murhekar, \href{https://arxiv.org/abs/2611.21387}{A polynomial-time algorithm for constant-factor {EFX} allocations of chores}, arXiv:2611.21387 (2026).
\newline\urlprefix\url{https://arxiv.org/abs/2611.21387}

\bibitem{mn}
I.~Caragiannis, D.~Kurokawa, H.~Moulin, A.~D. Procaccia, N.~Shah, J.~Wang, The unreasonable fairness of maximum {Nash} welfare, ACM Transactions on Economics and Computation 7~(3) (2019) 1--32.
\newblock \href {https://doi.org/10.1145/3355902} {\path{doi:10.1145/3355902}}.

\bibitem{lex}
B.~Plaut, T.~Roughgarden, Almost envy-freeness with general valuations, SIAM Journal on Discrete Mathematics 34~(2) (2020) 1039--1068.
\newblock \href {https://doi.org/10.1137/19m124397x} {\path{doi:10.1137/19m124397x}}.

\bibitem{cthree}
B.~R. Chaudhury, J.~Garg, K.~Mehlhorn, {EFX} exists for three agents, Journal of the ACM 71~(1) (2024) 1--27.
\newblock \href {https://doi.org/10.1145/3616009} {\path{doi:10.1145/3616009}}.

\bibitem{twogood}
G.~Amanatidis, G.~Birmpas, A.~Filos-Ratsikas, A.~Hollender, A.~A. Voudouris, Maximum {Nash} welfare and other stories about {EFX}, Theoretical Computer Science 863 (2021) 69--85.
\newblock \href {https://doi.org/10.1016/j.tcs.2021.02.020} {\path{doi:10.1016/j.tcs.2021.02.020}}.

\bibitem{matching}
Y.~Kobayashi, R.~Mahara, S.~Sakamoto, {EFX} allocations for indivisible chores: Matching-based approach, Theoretical Computer Science 1026 (2025) 115010.
\newblock \href {https://doi.org/10.1016/j.tcs.2024.115010} {\path{doi:10.1016/j.tcs.2024.115010}}.

\bibitem{aziztypes}
H.~Aziz, J.~Lindsay, A.~Ritossa, M.~Suzuki, \href{https://www.southampton.ac.uk/~eg/AAMAS2023/pdfs/p143.pdf}{Fair allocation of two types of chores}, in: Proceedings of the 22nd International Conference on Autonomous Agents and Multiagent Systems, IFAAMAS, 2023, pp. 143--151.
\newline\urlprefix\url{https://www.southampton.ac.uk/~eg/AAMAS2023/pdfs/p143.pdf}

\bibitem{tao}
B.~Tao, X.~Wu, Z.~Yu, S.~Zhou, On the existence of {EFX} (and {Pareto}-optimal) allocations for binary chores, Theoretical Computer Science 1042 (2025) 115248.
\newblock \href {https://doi.org/10.1016/j.tcs.2025.115248} {\path{doi:10.1016/j.tcs.2025.115248}}.

\bibitem{gm}
J.~Garg, A.~Murhekar, J.~Qin, New algorithms for the fair and efficient allocation of indivisible chores, in: Proceedings of the Thirty-Second International Joint Conference on Artificial Intelligence, IJCAI, 2023, pp. 2710--2718.
\newblock \href {https://doi.org/10.24963/ijcai.2023/302} {\path{doi:10.24963/ijcai.2023/302}}.

\bibitem{lin}
Z.~Lin, X.~Wu, S.~Zhou, Approximately {EFX} and {fPO} allocations for bivalued chores, in: Proceedings of the Thirty-Fourth International Joint Conference on Artificial Intelligence, IJCAI, 2025, pp. 3952--3960.
\newblock \href {https://doi.org/10.24963/ijcai.2025/440} {\path{doi:10.24963/ijcai.2025/440}}.

\bibitem{ebadian}
S.~Ebadian, D.~Peters, N.~Shah, \href{https://www.ifaamas.org/Proceedings/aamas2022/pdfs/p372.pdf}{How to fairly allocate easy and difficult chores}, in: Proceedings of the 21st International Conference on Autonomous Agents and Multiagent Systems, IFAAMAS, 2022, pp. 372--380.
\newline\urlprefix\url{https://www.ifaamas.org/Proceedings/aamas2022/pdfs/p372.pdf}

\bibitem{gm22}
J.~Garg, A.~Murhekar, J.~Qin, Fair and efficient allocations of chores under bivalued preferences, Proceedings of the AAAI Conference on Artificial Intelligence 36~(5) (2022) 5043--5050.
\newblock \href {https://doi.org/10.1609/aaai.v36i5.20436} {\path{doi:10.1609/aaai.v36i5.20436}}.

\bibitem{csnegative}
V.~Christoforidis, C.~Santorinaios, On the pursuit of {EFX} for chores: Non-existence and approximations, in: Proceedings of the Thirty-Third International Joint Conference on Artificial Intelligence, IJCAI, 2024, pp. 2713--2721.
\newblock \href {https://doi.org/10.24963/ijcai.2024/300} {\path{doi:10.24963/ijcai.2024/300}}.

\bibitem{note}
V.~Christoforidis, \href{https://arxiv.org/abs/2605.21448v2}{A note on {EFX} inapproximability for chores}, arXiv:2605.21448v2 (2026).
\newline\urlprefix\url{https://arxiv.org/abs/2605.21448v2}

\bibitem{twoapprox}
M.~Afshinmehr, M.~Ansaripour, A.~Danaei, K.~Mehlhorn, \href{https://arxiv.org/abs/2410.18655}{Approximate {EFX} and exact {tEFX} allocations for indivisible chores: Improved algorithms}, arXiv:2410.18655 (2024).
\newline\urlprefix\url{https://arxiv.org/abs/2410.18655}

\bibitem{zhou}
S.~Zhou, X.~Wu, Approximately {EFX} allocations for indivisible chores, Artificial Intelligence 326 (2024) 104037.
\newblock \href {https://doi.org/10.1016/j.artint.2023.104037} {\path{doi:10.1016/j.artint.2023.104037}}.

\bibitem{constant}
J.~Garg, A.~Murhekar, J.~Qin, Constant-factor {EFX} exists for chores, in: Proceedings of the 57th Annual ACM Symposium on Theory of Computing, ACM, 2025, pp. 1580--1589.
\newblock \href {https://doi.org/10.1145/3717823.3718305} {\path{doi:10.1145/3717823.3718305}}.

\bibitem{mahara}
R.~Mahara, Existence of fair and efficient allocation of indivisible chores, in: Proceedings of the 2026 Annual ACM-SIAM Symposium on Discrete Algorithms, SIAM, 2026, pp. 6742--6766.
\newblock \href {https://doi.org/10.1137/1.9781611978971.242} {\path{doi:10.1137/1.9781611978971.242}}.

\bibitem{supportedPPAD}
\href{https://www.cs.toronto.edu/~nisarg/papers/ef1-fpo-chores.pdf}{Computing fair and efficient allocations of indivisible chores is {PPAD}-complete}, {AI}-generated manuscript supervised by N.~Shah (2026).
\newline\urlprefix\url{https://www.cs.toronto.edu/~nisarg/papers/ef1-fpo-chores.pdf}

\end{thebibliography}
\end{document}